\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Logarithmic Incoherence Bounds for MANOVA Edges and Random Paving}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}

\begin{document}
\title[MANOVA edges and random paving]{Logarithmic Incoherence Bounds for MANOVA Edges and Random Paving}
\author{Luca Blanchi}
\date{December 23, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $P$ be an orthogonal projection of order $N$ and rank $q_N N$, with $q_N\to q\in(0,1)$. If the entries of $P-q_N I$ are $O((\log N)^{-1-\varepsilon})$ for some $\varepsilon>0$, both nontrivial spectral edges of a uniformly sampled principal submatrix of proportional size converge almost surely to the MANOVA edges. At exponent one, outliers can persist even when the empirical law has the predicted limit. We follow the resolvent through successive coordinate deletions and estimate the spectral mass of each coordinate in a gap. For Hermitian contractions satisfying the same entry bound, we obtain the sharp asymptotic norm bound $2\sqrt{p(1-p)}$ for random restrictions of density $0<p\le1/2$. In matrix completion, the predicted local rate of iterative hard thresholding holds for independent Haar singular spaces but can fail for deterministic spaces even under resolvent concentration at every fixed nonreal parameter.
\end{abstract}
\maketitle

\section{Introduction}

How small must the entries of a projection be, after centering, for random coordinate restrictions to have the same extreme eigenvalues as in the Haar model? The limiting empirical distribution alone gives only one side of each edge estimate. A single exceptional eigenvalue can change the norm of the restriction or the conditioning of a recovery problem.

For a Hermitian projection $P$ of order $N$, write
\[
 q_N=N^{-1}\operatorname{rank}P,\qquad
 \eta_N=\max_{i,j}|P_{ij}-q_N\delta_{ij}|.
\]
We assume $q_N\to q\in(0,1)$. Write $E_A$ for coordinate inclusion, $\Pi_A=E_AE_A^*$ and $K_A=E_A^* K E_A$. Unless otherwise stated, $S$ is uniform of size $pN+O(1)$, with deterministic size and fixed $0<p<1$. Random inputs are independent of the mask. Dimensions increase through distinct integers. No independence across dimensions is needed.
Put
\[
 b_\pm=b_\pm(p,q)=\big(\sqrt{q(1-p)}\pm\sqrt{p(1-q)}\big)^2.
\]
The MANOVA law in the selected coordinate space is
\[
 \mu_{p,q}=\frac{(p-q)_+}{p}\delta_0+\frac{(p+q-1)_+}{p}\delta_1+
 \frac{\sqrt{(b_+-x)(x-b_-)}}{2\pi p x(1-x)}
 \mathbf1_{(b_-,b_+)}(x)\,dx .
\]
Set $\mu_{1,q}=(1-q)\delta_0+q\delta_1$. Call eigenvalues in $(0,1)$ nontrivial.

\begin{theorem}\label{edges}
Suppose $\eta_N=O((\log N)^{-1-\varepsilon})$ for some fixed $\varepsilon>0$. Almost surely the empirical law of $P_S$ converges to $\mu_{p,q}$ and the smallest and largest nontrivial eigenvalues converge to $b_-$ and $b_+$. Eventually the multiplicities of zero and one are respectively
\[
 (|S|-Nq_N)_+\quad(p\ne q),\qquad (|S|+Nq_N-N)_+\quad(p+q\ne1).
\]
More generally, the same conclusions hold if, for some $a_N\to\infty$,
\begin{equation}\label{rate}
 \eta_N\le (\log N)^{-1}\exp(-a_N\sqrt{\log\log N}).
\end{equation}
\end{theorem}

The exponent one is sharp among fixed logarithmic powers. For any $p+q<1$, projections with $\eta_N=O(1/\log N)$ can have a nontrivial eigenvalue tending to one. Even the implied constant can be arbitrarily small if $p$ is chosen afterwards (Section~\ref{blocks}). Whether $\eta_N=o(1/\log N)$ suffices remains open here.

For ordinary Haar projections the problem belongs to Jacobi ensemble theory \cite{Collins,Johnstone}. Kunisky \cite{Kun} gives general criteria for the MANOVA law. Jiang \cite{JK} obtains edge convergence from high moments of alternating products. The closest result is Jiang and Xu \cite[Theorem 4.1]{JX}, who obtain both edges and the multiplicities under $\eta_N=O(N^{-1/2+1/32768})$, with stretched exponential probability estimates. We relax the entry condition by following individual resolvent entries through a sequence of nested minors.

Kline \cite{Kline} proves strong asymptotic freeness for conjugations built from random signs, permutations and a unitary with entries of size at most $N^{-1/2+o(1)}$. In our model the only randomness needed is the choice of retained coordinates.

\begin{theorem}[Random paving]\label{paving}
Let $A_N$ be Hermitian contractions with $\max_{ij}|(A_N)_{ij}|$ bounded as in \eqref{rate}. For $0<p\le1/2$ almost surely
\[
 \limsup_N\|(A_N)_S\|\le 2\sqrt{p(1-p)} .
\]
There exist real symmetric examples with zero diagonal for which the minimum over all such subsets tends to this bound. Their entries are $O(\sqrt{\log N/N})$.
\end{theorem}

In particular a uniform balanced partition into $r\ge2$ parts gives the sharp asymptotic bound $2\sqrt{r-1}/r$ on the largest block norm. Popa and Vaes \cite[Remark 4.2]{PV} ask about this constant for the diagonal inclusion in the Kadison--Singer problem. Our upper bound concerns sequences with small entries. Tropp \cite[Theorem 5]{Tropp} proves random paving for the fixed logarithmic powers in Theorem~\ref{edges}, choosing a sufficiently small density for a prescribed norm bound. Here we fix the density and determine the optimal universal bound.

The distinction between convergence of the empirical law and convergence of the edges arises in matrix completion. Vu, Chunikhina and Raich \cite[Conjecture 1]{VCR} predict the local convergence rate of an iterative algorithm from the lower MANOVA edge. In Section~\ref{random} we prove their prediction for independent Haar singular spaces. We also construct deterministic spaces with constant leverage scores for which the empirical law is unchanged but the smallest eigenvalue tends to zero arbitrarily fast. The example satisfies the concentration condition of \cite{VCR} for every fixed nonreal spectral parameter.

\subsection{Outline}
Delete one uniformly chosen coordinate at a time. Along a characteristic of free compression, the change in spectral parameter cancels the leading conditional drift of the resolvent. The remaining fluctuations depend on products of two entries in the deleted column and row. Section~\ref{rows} controls these products by keeping track of the large entries of each row, including those already removed.

The resulting diagonal error is too large to exclude outliers directly. In Section~\ref{filter} we take divided differences across a gap. The part of the resolvent coming from the bulk is analytic there and nearly disappears. Iteration shows that each coordinate has spectral mass $o(1/\log N)$ in the gap. This is the scale needed in Section~\ref{transport} to follow a moving interval with an exponentially localized test function.

\section{Resolvents of nested minors}\label{rows}

Write $L=\log N$. By decreasing $a_N$ if necessary, \eqref{rate} takes the form
\[
 \eta_N\le L^{-1-\epsilon},\qquad
 \epsilon=\epsilon_N\to0,\qquad \epsilon^2\log L\to\infty .
\]
The last condition lets us absorb factors $\exp(O(1/\epsilon))=L^{o(\epsilon)}$. We use the following scales throughout:
\[
 r=L^{-1-\epsilon/2},\quad M_0=r\sqrt L,\quad
 V=L^{-1-3\epsilon/4},\quad h=L^{-\epsilon/16}.
\]
In the martingale estimate, products of entries of size at most $2r$ give fluctuations of order $r\sqrt L=M_0$. We control larger entries separately. Section~\ref{filter} uses resolvents at distance at most $h$ from the real axis to estimate spectral mass in a gap. The inequality $M_0^2/h^2=o(V)$ allows us to iterate the estimate down to $\exp(O(1/\epsilon))V=o(1/L)$, the bound needed in Section~\ref{transport}.

\subsection{Characteristics}
For $0<s\le1$ set $g^{(s)}(z)=\int(y-z)^{-1}\,d\mu_{s,q_N}(y)$, and put $g_0=g^{(1)}$. The free compression formulas \cite{NS,Huang} are
\begin{equation}\label{free}
 \Phi_s(w)=w+\frac{1-s}{g_0(w)},\quad
 \omega_s(z)=z-\frac{1-s}{s g^{(s)}(z)},\quad
 g_0(\omega_s(z))=s g^{(s)}(z).
\end{equation}
Here $\Phi_s(\omega_s(z))=z$. One can also check the formulas directly. Substitution of $g_0(w)=-(1-q_N)/w+q_N/(1-w)$ gives
\[
 sz(z-1)g^2+[q_N-s+(2s-1)z]g-(1-s)=0 .
\]
The branch $g\sim-1/z$ gives the stated density and atoms by Stieltjes inversion.

Use an independent uniform ordering and let $H_n$ be the minor on the first $n$ labels, retaining the original labels. For a target size $m\ge s_0N$ with $s_0>0$ fixed and a nonreal point $z$, set
\[
 t=m/N,\quad w=\omega_t(z),\quad z_n=\Phi_{n/N}(w),\quad
 g_n=Ng_0(w)/n\qquad(m\le n\le N).
\]
Thus $z_m=z$, $g_m=g^{(t)}(z)$ and
\begin{equation}\label{step}
 z_{n-1}-z_n=1/(ng_n),\qquad g_{n-1}-g_n=g_n/(n-1).
\end{equation}
We use trajectories satisfying, with uniform constants,
\begin{equation}\label{regular}
 |g_n|\asymp1,\quad |\Im z_n|\gg 1/\lambda,\quad
 |\Im g_n|\ll |\Im z_n|,\quad
 \operatorname{dist}(w,\{0,1\})\gg1,
\end{equation}
where $1\le\lambda=O(1/(\epsilon h))$. These hold on fixed compact subsets of the upper half-plane by \eqref{free}, since $z_n$ interpolates between $z$ and $w$ with $\Im w\ge\Im z$. Reflection covers the lower half-plane. Section~\ref{filter} verifies them near real gaps.

\begin{proposition}\label{entries}
Under \eqref{regular}, for every fixed $D>0$, except with probability $O_D(N^{-D})$,
\[
 \max_{m\le n\le N}\max_{ij}|[(H_n-z_n I)^{-1}]_{ij}-g_n\delta_{ij}|
 \le C_D M_0 .
\]
\end{proposition}

\subsection{One deletion}
We first compute the drift. The shift in $z_n$ cancels the leading part of the change in the resolvent caused by deleting a row and column. The remaining drift is controlled by the current error.
At size $n>m$ abbreviate
\[
 R=(H_n-z_n I)^{-1},\qquad T=(H_n-z_{n-1}I)^{-1}.
\]
Put $A=R-\diag R$, $U=T-\diag T$ and $g=g_n$.
Write $M$ for the current maximum centered error, freezing each entry at its last value when either label dies. Initially $M=O(\eta_N)$ since the resolvent of a projection is affine in the projection. Work up to a stop at $M>K M_0$, including the crossing increment. A second stop will be specified below. Expectations $\E_n$ condition on the deletion history up to size $n$.

Before stopping, all rows and columns of $R$ have bounded Euclidean norm by
\[
 \sum_j|R_{ij}|^2=\sum_j|R_{ji}|^2=\Im R_{ii}/\Im z_n
\]
and $\lambda M_0=o(1)$. Since $\|R\|+\|T\|\le C\lambda$,
\[
 \|T-R\|\le a=C\lambda^2/n,\qquad
 \|T-R-R^2/(ng)\|\le C\lambda^3/n^2.
\]
Thus $T$ has bounded row and column norms and $|T_{ll}|\gg1$.

If $l$ is deleted, the Schur complement gives the centered increment
\begin{equation}\label{inc}
 Y_{ij}=\mathbf1_{\{l\notin\{i,j\}\}}D_{ij}-U_{il}U_{lj}/T_{ll},
 \qquad D=T-R-(g_{n-1}-g)I .
\end{equation}
With $b_{ij}=|\{i,j\}|$ the exact drift is
\begin{equation}\label{drift}
 n\E_nY_{ij}=(n-b_{ij})D_{ij}
 -(T\diag(1/T_{ll})T)_{ij}+b_{ij}T_{ij}.
\end{equation}
The last term restores the excluded labels. Now $nD=R^2/g-gI+O(\lambda^3/n)$ in operator norm. Replacing $R^2$ by $T^2$ here costs $O(\lambda^3/n)$. The remaining product $T\diag(1/g-1/T_{ll})T$ has entries $O(M+a)$ and row and column norms $O(\lambda(M+a))$. In particular
\begin{equation}\label{bounds}
 n|\E_nY_{ij}|\le C(M+\lambda^3/n),\qquad
 \|(n\E_nY_{ij}-2A_{ij})_{j\ne i}\|_2
 \le C(\lambda M+\lambda^3/n).
\end{equation}

\subsection{A truncated power}
The product in \eqref{inc} has small variance when both factors are at most $2r$ in modulus. If either is larger, we will sum the absolute values of the products instead. This requires a bound on the large entries of a row over its entire lifetime. We record part of the contribution of each deleted entry so that the same bound controls past deletions and the entries still present.

Put
\[
 P_0=2\lceil20/\epsilon\rceil+2,\qquad
 b_N=L^{-1-3\epsilon/5},\qquad b_{n-1}=b_n\exp(C_1P_0/n).
\]
For every fixed $C_1$ we have $b_n\le r$ eventually. At radius $b$ write
\[
 H(x)=\min(1,(x/b)^{P_0-2}),\quad f(x)=x^2H(x),\quad
 F(x)=2\int_0^x tH(t)\,dt .
\]
Thus $2f/P_0\le F\le f$.

For each live row of $A$ take the sum of $F$ of its absolute entries at radius $b_n$, plus half the contributions of all previously deleted entries at their deletion radii. Do the same for columns. Before each deletion increase the radius to $b_{n-1}$ on live entries only. Store the removed contribution at this radius and freeze the whole row or column if its own label dies. Let $Q$ be the maximum of all these sums, including frozen ones, before changing radius. Initially $Q=o(V)$ by the row and column bounds and $(CL^{-2\epsilon/5})^{P_0-2}=o(V)$.

Stop also when $Q>BV$, where $B=\exp(C_2P_0)$. Below, constants are uniform in $N$ for fixed stopping parameters. Write $W=Q+V$ and use the new radius. For a row $v=A_{i,:}$ set $S_i=\sum_j f(|v_j|)$ and $Q_i'=\sum_j F(|v_j|)$. The change due to the radius alone satisfies
\[
 \Delta_i\le -C_1P_0(S_i-Q_i')/n .
\]
Indeed $\partial_{\log b} F=-2(f-F)$ and $(f-F)/b^2$ is nonincreasing in $b$, so integration gives the extra factor $2\exp(-2C_1P_0/n)\ge1$.

Each row and column of $U$ has sum of $F$ at most $Q+Ca$ by $F'(x)\le2x$ and the shift bound. We use
\[
 H(x)y^2\le16 f(x)+C F(y),\qquad
 xH(x)y\le C(f(x)+F(y)).
\]
For the first inequality separate $y\le4x$ and $y\ge2b$. In the remaining case $H(x)\le 2^{2-P_0}H(y)$. The second follows from the first.

\subsection{Controlling the large entries}
Let $Y$ denote row $i$ of \eqref{inc} with its diagonal set to zero. Write $u_j=v_jH(|v_j|)$ and $Z_l=2\Re\sum_j\overline{u_j}Y_j$. The increment of the row sum is at most
\[
 \Delta_i+Z_l+D_l'-\tfrac12 F(|v_l|),\qquad
 D_l'=CP_0\sum_j |Y_j|^2(H(|v_j|)+V).
\]
Here $Y_l=0$. To verify the Taylor remainder, note that the Hessian of $F(|z|)$ has norm at most $CP_0 H(|z|)$ on either side of the join. We have $\|Y\|_\infty\le C(a+P_0W)$ since the squared entries of $U$ are $O(P_0W)$. For $t=bL^{-2/(P_0-2)}$ we have $H(t)=L^{-2}\le V$ and $P_0\|Y\|_\infty/t=o(1)$, since $V/b_N=L^{-3\epsilon/20}$ and $B=L^{o(\epsilon)}$. Hence $H(|v_j|+|Y_j|)\le2H(\max(|v_j|,t))$.

The scalar inequalities give $\sum_j H(|v_j|)|U_{lj}|^2\le C(S_i+W)$. Therefore
\[
 D_l'\le CP_0(a^2+(S_i+W)|U_{il}|^2),\qquad
 n\E_nD_l'\le CP_0(S_i+W).
\]
Also $\|u\|_2^2\le S_i$, so \eqref{bounds} gives $n|\E_n Z_l|\le C(S_i+V)$ since $\lambda M_0=o(\sqrt V)$.

\emph{A one-sided bound.}
Deleting $l$ releases half of $F(|v_l|)$. We use this amount to reduce positive increments, leaving negative increments unchanged. Put
\[
 J_l=Z_l-\min((Z_l)_+,F(|v_l|)/2)+D_l'.
\]
This retains an upper bound on the increment after adding $\Delta_i$. Taking $C_1$ sufficiently large absorbs the $S_i$ term, giving
\begin{equation}\label{qdrift}
 \Delta_i+\E_n J_l\le CP_0W/n .
\end{equation}

For the variance put $d_l=\sum_j U_{lj}\overline{u_j}$. Then $\|d\|_2\le C\lambda\sqrt{P_0W}$ and $\|d\|_\infty\le CP_0W$ by the second scalar inequality. The sum of $|U_{il}|^2$ over $|U_{il}|>r$ is at most $CP_0W$. Splitting there gives
\[
 n\E_n Z_l^2\le C(na^2P_0W+r^2\lambda^2P_0W+P_0^3W^3).
\]
For $D_l'$ multiply its mean bound by its maximum $O(P_0a^2+P_0^3W^2)$. Clipping decreases the absolute linear term. When $|v_l|>r$ the loss $F(|v_l|)/2\ge |v_l|^2/P_0$ absorbs the term $C|v_l|P_0W$ up to $CP_0^3W^2$. Thus
\[
 J_l\le C(a\sqrt{P_0W}+(r+a)P_0W+P_0^3W^2+P_0a^2).
\]
Since $r^2\lambda^2 L/V=O(\epsilon^{-2}L^{-\epsilon/8})$, $rL=L^{-\epsilon/2}$ and $VL=L^{-3\epsilon/4}$, every fixed power of $P_0,B$ is absorbed. Consequently $n\E_n J_l^2=o(V^2/L)$ and $J_l\le o(V/L)$. Centering preserves this one-sided bound by Cauchy--Schwarz.

Only an upper bound on the centered jumps is needed. Freedman's inequality \cite[Theorem 1.1]{Freedman} gives a bound $V$ on every upper partial sum of the stopped centered increments, with failure $O_D(N^{-D})$ even after taking a union over rows and columns. For columns apply the argument to the transpose. Summing \eqref{qdrift} and using discrete Gronwall gives $Q\le V\exp(CP_0)$ through the crossing step. Choose $C_2$ larger than this constant in the exponent.

\begin{proof}[Conclusion of Proposition~\ref{entries}]
In \eqref{inc} separate the product whenever either factor in the numerator exceeds $2r$ in modulus. Its absolute value is then bounded by $C(F(|A_{il}|)+F(|A_{lj}|))$, since the larger unshifted entry exceeds $3r/2$. The sum of the conditional expectations of these absolute values is $O(BV)$ up to stopping. The actual sum is also $O(BV)$ on the preceding success event, by the stored half contributions. Both are $o(M_0)$.

The remaining increments are bounded by $C(a+r^2)$ with conditional second moments $O(a^2+r^2/n)$ by the row norms. Apply Freedman's inequality to both signs of their centered real and imaginary parts. All partial sums are bounded by $C_D M_0$ with failure $O_D(N^{-D})$ after a union bound, since $M_0^2=Lr^2$. Adding the large terms and summing the full drift in \eqref{bounds} gives $M\le K_D M_0$ by Gronwall. Take $K>K_D$. Neither stopping threshold is crossed on simultaneous success. In particular, on the same event $Q\le BV$ at every step, including the contributions stored at past deletions. We will use this pathwise bound again in Section~\ref{filter}.
\end{proof}

In particular the diagonal spectral measures converge weakly to their comparisons, uniformly over labels and sizes $n\ge s_0N$. For any fixed tolerance in bounded Lipschitz distance, approximate a finite net of test functions on $[0,1]$ by linear combinations of constants and nonreal resolvents. These are dense by partial fractions, difference quotients and Stone--Weierstrass. A union bound over sizes gives failure $O_D(N^{-D})$.

\section{Spectral mass in a gap}\label{filter}

Fix a real gap point $x\notin\supp\mu_{p,q}$. For the limiting maps in \eqref{free}, $w_0=\omega_p(x)$ is real, lies outside $\{0,1\}$ and has $g_0(w_0)\ne0$, $\Phi_p'(w_0)>0$. Indeed a zero of $g^{(p)}$ would send $\omega_p$ to infinity, contradicting $g_0(w)\sim-1/w$ in \eqref{free}. Now $\omega_p'(x)>0$ by differentiation, and the local inverse extends $g_0$ analytically across $w_0$.

Return to the finite maps. Choose $s_0<p$ and a closed interval $I$ about $w_0$ so that for $s_0\le s\le1$ the derivatives $\Phi_s'$ on $I$ are uniformly positive and $g_0$ is bounded away from zero there. This is possible since $\Phi_s'=1-(1-s)g_0'/g_0^2$ increases with $s$. The images $\Phi_s(I)$ are uniformly separated from the comparison supports. Indeed the local inverse maps a small upper half-disc into the upper half-plane and coincides with $\omega_s$ there. For $\Im z>0$ the map $w\mapsto z-(1-s)/g_0(w)$ has at most one interior fixed point by Schwarz's lemma. Thus the transform extends with real values across the image. Compactness gives uniform disks, including at $s=1$.

\begin{proposition}\label{mass}
On a fixed smaller interval $I'$ about $w_0$, except with probability $O_D(N^{-D})$,
\[
 \max_{n\ge s_0N}\max_i
 [\mathbf1_{\Phi_{n/N}(I')}(H_n)]_{ii}
 \le \exp(O_D(1/\epsilon))V=o(1/L).
\]
\end{proposition}

\begin{proof}
We first apply a positive rational filter to the diagonal resolvent. This gives a bound of order $\exp(O(1/\epsilon))M_0$ on the mass in the gap. To improve it, we apply the same filter to the increments along the whole trajectory. The mass bound from the preceding step controls the part of each increment coming from eigenvalues in the gap.

Put $k=\lceil100/\epsilon\rceil$, $d=2k-1$. For each target size $m\ge s_0N$ and center $v=\Phi_t(w)$, $t=m/N$, use the $2k$ points $\zeta=v+hu_j$, where the $u_j$ are the numbers $\pm i l/k$, $1\le l\le k$, in increasing imaginary order. Here $i$ in the nodes denotes the imaginary unit. The trajectories
\[
 z_n(\zeta)=\Phi_{n/N}(\Phi_t^{-1}(\zeta)),\qquad
 g_n(\zeta)=(N/n)g_0(\Phi_t^{-1}(\zeta))
\]
are uniformly analytic on a fixed disk at $v$ and satisfy \eqref{regular} at the nodes with $\lambda=O(k/h)$ by the positive derivatives. Throughout this proof $\exp(Ck)$ denotes a bound with $C$ uniform in $N$ and in the iteration step. Its value may change from line to line.

\emph{A positive filter.}
Write $[a,b]f$ for the divided difference of $f(v+hu_j)$ with respect to the scaled nodes $u_a,\ldots,u_b$, numbered from zero. At order $j=b-a$ the sum of absolute coefficients is at most $(2k)^j/j!\le\exp(2k)$ by the spacing. The product rule reads
\[
 [a,b](fg)=\sum_{l=a}^b[a,l]f\,[l,b]g.
\]
For a resolvent the full difference gives a positive kernel,
\[
 \frac{(k!)^2 h}{k^{2k}}[0,d]\frac1{y-\zeta}
 =\prod_{l=1}^k\frac{l^2(h/k)^2}{(y-v)^2+l^2(h/k)^2}.
\]
This kernel is bounded below by $\exp(-\sum_{l\ge1}l^{-2})$ within $h/k$ of $v$ and is at most $(Ch)^{2k}$ on the comparison support. Cover each target interval by $O(k/h)$ balls of radius $h/k$ with centers inside it. If $E$ bounds $|[0,d]((H_m-\zeta I)^{-1}_{ii}-g_m)|$ at the target size $m$ for all these centers, the mass on the whole interval is at most
\begin{equation}\label{cover}
 C\frac{k}{h}\big(hE+(Ch)^{2k}\big)\le CkE+o(V).
\end{equation}
Indeed, the filter contributes a factor $h(k!)^2/k^{2k}\le h$ to the error at each center, and $(2k-1)\epsilon/16>12$ for large $N$. Proposition~\ref{entries} gives $E\le C_D\exp(2k)M_0$, proving the initial bound on $I$. All unions over nodes, centers, sizes and iteration steps have polynomial cardinality.

\emph{Improving the estimate.}
Use $b_*=\lceil\log_2(16/\epsilon)\rceil$ successive shrinkages of $I$, each removing a margin comparable to $1/b_*$ at either end and leaving a fixed interval about $w_0$. Suppose the current mass bound on $J$ is $D_0$ between $V$ and $\exp(Ck)M_0$. For centers in the next interval we prove the bound
\begin{equation}\label{improve}
 \exp(Ck)(V+M_0\sqrt{D_0}/h).
\end{equation}
Stop before a deletion if the current mass bound or the pre-deletion bounds of Section~\ref{rows} fail at any node. These checks use only the current history. We intersect the resulting martingale events with earlier success events afterwards.

Set $\rho=k\sqrt{D_0}/h$ and $\theta=2C_3 b_*^2 h$ for a large fixed $C_3$. For every row or column of $T,U$ in Euclidean norm, and each reciprocal $1/T_{ll}$ and $1/(gT_{ll})$, the differences of order $j$ are bounded by
\begin{equation}\label{analytic}
 C((\theta/2)^j+\exp(2k)\rho).
\end{equation}
To see this, omit the spectral subspace of $H_n$ on $\Phi_{n/N}(J)$. Its contribution at the nodes to each row or column is $O(\rho)$ by the mass bound. On the complement the spectral distance at $z_{n-1}(v)$ is at least $c/b_*$ since the shift is $O(1/N)$. The derivative of the resolvent on this complement is thus $O(b_*^2)$ on a disk of radius $c'/b_*$. Starting at a node, its rows and columns have bounded norm and its diagonal stays away from zero on a smaller disk of radius $c''/b_*^2$. The same bounds hold for the reciprocal functions there.

Cauchy's formula for divided differences gives the first term of \eqref{analytic}, and the coefficient bound gives the second, also for reciprocals by subtraction at the nodes.

\emph{Drift.}
For $X_i=R_{ii}-g$ track the maximum $H_n^*$ of $\theta^{d-j}|[a,b]X_i|$ over all labels and orders, freezing values upon deletion. Initially it is $O(\theta^d)$ by analyticity. For a live diagonal, \eqref{drift} gives
\[
 n\E_nY_{ii}=X_i+\sum_l T_{il}T_{li}\frac{X_l}{gT_{ll}}+O(\lambda^3/n).
\]
Here replacing $T_{ll}-g$ by $X_l$ costs $O(\lambda^2/n)$ by the row and column bounds. Apply the product rule with $j_0$ differences on $X_l$. The analytic terms of \eqref{analytic} on the other three factors cost at most $C2^{-(j-j_0)}H_n^*$ after weighting and summing by Cauchy--Schwarz. Summing over the allocations of the remaining differences costs a constant independent of $k$, since
\[
 \sum_{a'=0}^{\infty}\binom{a'+2}{2}2^{-a'}=8 .
\]
The remaining terms cost $\exp(Ck)\rho M_0$ since unweighted differences of $X_l$ are $O(\exp(2k)M_0)$ and $\exp(2k)\rho=o(1)$. Thus the weighted drift times $n$ is bounded by
\[
 C H_n^*+\exp(Ck)(\rho M_0+\lambda^3/n).
\]

\emph{Fluctuations.}
In the random product in \eqref{inc} exclude a label $l$ whenever either $|U_{il}|$ or $|U_{li}|$ exceeds $2r$ at \emph{any} node. At every node the product on this set is bounded by a constant times the sum of the corresponding potentials over all nodes. The realized and predictable sums of these terms cost $\exp(Ck)V$ after taking differences, by the simultaneous bound $Q\le BV$ in Section~\ref{rows}.

The set of remaining labels is the same at every node, so restriction to this set commutes with divided differences. Each difference of a $U$ factor there is bounded pointwise by $2r\exp(2k)$. In each product term one factor has order at least $j/3$. If this factor is an entry of $U$, use \eqref{analytic} in $\ell^2$ over $l$ and bound the other entry pointwise. If it is the reciprocal, apply \eqref{analytic} to it and take one $U$ factor in $\ell^2$ and the other pointwise. Since $d-j+j/3\ge d/3$, the weighted $\ell^2$ bound is
\[
 \exp(Ck)r(\theta^{d/3}+\rho).
\]
Thus the centered small increments, including the shift, have jumps at most $\exp(Ck)(r^2+\lambda^2/N)$ and total predictable variance at most
$\exp(Ck)(r^2(\theta^{d/3}+\rho)^2+\lambda^4/N)$.
Since $\theta\le L^{-\epsilon/32}$ eventually, $\theta^{d/3}\le V$. Freedman's inequality bounds the partial sums by $\exp(Ck)(V+M_0\rho)$ with the required probability, using $Lr^2\le V$. Gronwall's inequality gives the same bound on $H_m^*$. At order $d$ the weight is one. Applying \eqref{cover} and substituting $\rho=k\sqrt{D_0}/h$ gives \eqref{improve}.

\emph{Iteration.}
Starting at $\beta_0=1/2+\epsilon/2$, the bounds are $\exp(C'k)L^{-\beta_j}$ with
\[
 \beta_{j+1}=\min(1+3\epsilon/4,\ 1/2+7\epsilon/16+\beta_j/2).
\]
One constant $C'$ suffices because the previous coefficient enters under a square root. The affine recurrence has fixed point $1+7\epsilon/8$, so $2^{-b_*}\le\epsilon/16$ ensures that the cap is attained. This proves the proposition.
\end{proof}

\section{Following a gap by single deletions}\label{transport}

\begin{proof}[Proof of Theorem~\ref{edges}]
Weak convergence follows from Section~\ref{rows}. To exclude even a single eigenvalue near a gap point $x$, we track the trace of a function localized on the scale $1/\log N$ about a moving center. The trace detects individual eigenvalues, while Proposition~\ref{mass} controls its change under one deletion.

\emph{The moving center.}
With $w_0$ as in Section~\ref{filter} put
\[
 c_n=\Phi_{n/N}(w_0),\qquad a_n=1/g^{(n/N)}(c_n).
\]
Then $c_{n-1}-c_n=a_n/n$, $|a_n|\asymp1$ and $c_m\to x$ whenever $m/N\to p$. Choose $R_0>0$ so the interval of radius $3R_0$ about $c_n$ stays in the tube of Proposition~\ref{mass} and misses the comparison support. For $H=H_n$ put
\[
 E=\mathbf1_{[c_n-2R_0,c_n+2R_0]}(H),\qquad B=H|_{\im E}.
\]
On the event in Proposition~\ref{mass} we have $\max_i E_{ii}\le\mu=o(1/L)$ with a deterministic bound. For $|y-c_n|\le \rho\le R_0$ let $b_i(y)$ be the $i$th diagonal entry of the inverse of $H-yI$ on $\ker E$, extended by zero. A continuous cutoff and uniform diagonal weak convergence give $b_i(c_n)=1/a_n+o(1)$, since the omitted mass is $o(1)$. The derivative is bounded by $R_0^{-2}$. Hence for small fixed $\rho$ the sign agrees with that of $a_n$ and
$|1/b_i(y)-a_n|\le\delta=C\rho+o(1)$.

The weak convergence check can be made with deterministic tolerances tending to zero. For tolerance $1/j$ choose increasing thresholds $N_j$ beyond which the simultaneous failure probability in Section~\ref{rows} is at most $N^{-3}$. Use tolerance $1/j$ for $N_j\le N<N_{j+1}$. Each check at size $n$ depends only on the current minor.

\emph{The effect of one deletion.}
Write $N_A(y)$ for the number of eigenvalues strictly below $y$. For the minor $H'$ deleting $i$ and $u=Ee_i$,
\begin{equation}\label{inertia}
 N_{H'}(y)-N_H(y)+\mathbf1_{\{a_n<0\}}
 =N_{B+b_i(y)^{-1}uu^*}(y)-N_B(y).
\end{equation}
Indeed, for the form $H-yI$ on $\ker E$ split off the line generated by the restricted inverse applied to $e_i$. Its form value is $b_i(y)$. The zero coordinate constraint fixes its coefficient at $-u^*v/b_i(y)$ for $v\in\im E$, giving the stated rank-one correction even at eigenvalues.

\emph{A localized trace.}
Take $f(y)=1/\cosh(k(y-c_{n-1}))$ with $k=K L$ for fixed $K$. We have $|f'|\le kf$ and $|f''|\le2k^2f$. Integrate \eqref{inertia} against $-f'$, replacing the varying coefficient by $a_n$. The tails outside the window cost $O(\exp(-k\rho))$ by interlacing and the constant term integrates to zero on the whole line. Inside, bracket the counts by those for $a_n\pm\delta$. Their nonnegative difference integrated against $kf$ over the whole line bounds the error by
\[
 k\int_{a_n-\delta}^{a_n+\delta} F(t)\,dt,\qquad
 F(t)=\langle u,f(B+tuu^*)u\rangle ,
\]
by differentiating the trace of a primitive of $f$.

For a smooth function $v$, the derivative of $\langle u,v(B+tuu^*)u\rangle$ integrates the first divided difference of $v$ against two copies of the spectral measure of $u$ at time $t$. This follows for polynomials by differentiation and then by approximation in $C^1$. For $v=f,f'$ the divided differences are bounded respectively by $Ck(f(y)+f(z))$ and $Ck^2(f(y)+f(z))$. Use the derivative bounds for $|y-z|\le1/k$ and the endpoint values otherwise. Since the measure has mass at most $\mu$, we have $|F'|\le Ck\mu F$, hence $F(t)\le2F(0)$ for bounded $t$. Applying the second estimate to the trace derivative yields
\[
 \tr f(H')-\tr f(H)=a_n\langle u,f'(B)u\rangle
 +O((\delta+k\mu)kF(0)+\exp(-k\rho)).
\]
Average over $i$. The main term is $a_n\tr f'(H)/n$ up to the exponentially small tail. The shift $c_{n-1}-c_n=a_n/n$ contributes $-a_n\tr f'(H)/n$ to first order, canceling this term. With $f_n(y)=1/\cosh(k(y-c_n))$ and $X_n=\tr f_n(H_n)$, functional calculus and Taylor's formula give
\[
 \E_n X_{n-1}\le(1+(C_0\rho+o(1))k/n)X_n+C\exp(-k\rho).
\]
Here $C_0$ is independent of $\rho,K$ and the relative Taylor error is $O(k^2/n^2)$.

\emph{Propagation.}
Split the time range into finitely many intervals with $\sum 1/n\le1/(8(C_0+1))$ on each. Start with $\rho$ smaller than the initial gap radius and halve it after each interval. On each interval set the process to zero for the rest of that interval if the initial gap is absent or if the mass or weak convergence bound fails at the current minor. These tests are adapted to the deletion history. Since $X_n\ge0$, stopping in this way preserves the upper recurrence.

Starting at $X_n\le2N\exp(-k\rho)$ it gives expectation at most $CN\exp(-3k\rho/4)$ throughout the interval. An eigenvalue within $\rho/2$ gives $X_n\ge\exp(-k\rho/2)$. A union bound costs at most $CN^2\exp(-k\rho/4)$ in probability. Choose $K$ using the smallest radius to make this summable. Induction over the intervals and Proposition~\ref{mass} give an empty neighborhood of $x$ eventually almost surely. A compact exhaustion and finite covers yield convergence of the spectra to the limiting support in Hausdorff distance.

\emph{The endpoint atoms.}
Hausdorff convergence alone does not exclude nontrivial eigenvalues approaching an atom at zero or one. To separate them from the atoms we also use the complementary mask.

For $P=WW^*$ with orthonormal columns the matrices $W^*\Pi_S W$ and $W^*\Pi_{S^c}W$ sum to the identity and have the nonzero spectra of the respective compressions. If $p<q$ the spectrum stays away from zero. If $p>q$ the complementary spectrum stays away from one, giving full column rank and excluding stray positive eigenvalues below the band by reflection. Likewise if $p+q<1$ the spectrum stays away from one, and if $p+q>1$ the complementary compression is positive definite, giving unit multiplicity $Nq_N-|S^c|$. The reflected band has endpoints $1-b_\mp(1-p,q)=b_\pm(p,q)$. Weak convergence supplies mass just inside each edge, also on the critical lines.
\end{proof}

The proof applies unchanged to independent Bernoulli selectors of mean $p$. Take the first $m$ labels of the uniform ordering, where $m$ is an independent binomial count. Almost surely $m/N\to p$, and all the gap and diagonal estimates hold simultaneously along the ordering.

\section{The logarithmic obstruction}\label{blocks}

Bourgain and Tzafriri \cite[Example 2.2]{BT} exhibited an obstruction to random paving at entry size $O(1/\log N)$, as recalled by Tropp \cite[after Theorem 5]{Tropp}. In the frame example of Jiang and Xu \cite[Section 7.2]{JX}, a fully sampled block forces an eigenvalue at one. Here a partially sampled block produces an outlier strictly inside $(0,1)$, even for an arbitrarily small leading constant in the entry bound if we may choose $p$ afterwards.

\begin{proposition}
For any $q\in(0,1)$ and $c>0$ there exist $0<p<\min(q,1-q)$ and deterministic real projections with $q_N\to q$, $\eta_N\log N\to c$ and the MANOVA bulk law for which almost surely eventually
\[
 0<\lambda_{\min}(P_S),\qquad b_+(p,q)+\delta<\lambda_{\max}(P_S)<1
\]
for some fixed $\delta>0$.
\end{proposition}
\begin{proof}
Put $C=(1-q)/c$ and $a=K\sqrt p$ with $K>2\sqrt{q/(1-q)}$. For small enough fixed $p$,
\[
 C\log(1/p)>3,\quad Ca\log(1/p)<1,\quad
 q+(1-q)a>b_+(p,q),\quad p<a<1 .
\]
Partition the coordinates into $B=\lfloor N/(C\log N)\rfloor$ nearly equal blocks of lengths $l_j=C\log N+O(1)$. Let $A$ project onto the span of their indicators. Add to $A$ a Haar projection of rank $k-B$ in $\ker A$, where $k=\lfloor qN\rfloor$. With $b=(k-B)/(N-B)$, Haar concentration \cite[Theorem 5.17]{Meckes} and a union bound give
\[
 \max_{ij}|(P-bI-(1-b)A)_{ij}|=O(\sqrt{\log N/N})
\]
almost surely. Since $k/N=b+(1-b)B/N$, the diagonal errors are $O((\log N)^{-2})$ and the within-block off-diagonal entries give the claimed limit.

To see the bulk law, generate the Haar summand by projecting $k-B$ independent standard Gaussian columns onto $\ker A$. The resulting range of $P$ contains the original columns. Extend their span to a Haar $k$-plane by $B$ fresh columns. The projections differ by rank at most $2B=o(N)$, so interlacing and Theorem~\ref{edges} for the Haar plane give the assertion. For any mask containing no full block, projection onto $\ker A$ is injective on its coordinate space. Its image meets the Haar summand trivially almost surely since $|S|+k<N$. The intersection of the coordinate space with $\ker A$ also meets the complementary Haar plane trivially since $|S|\le k-B$. Thus neither endpoint occurs. There are finitely many masks per dimension. Fix realizations with these properties and the entry bound, using Fubini for the bulk law.

The probability of a full block is at most $N^{1-C\log(1/p)+o(1)}$. Mark the first $\lceil a l_j\rceil$ coordinates of each block. Under Bernoulli sampling of mean $|S|/N$, failure to include any marked set has probability at most $\exp(-N^{1-Ca\log(1/p)+o(1)})$ by independence. Conditioning on the total costs at most $N+1$ since it is a mode. Both failures are summable. The normalized indicator of a selected marked set has Rayleigh quotient at least $b+(1-b)a-o(1)$ by the entry bound, proving the claim.
\end{proof}

For prescribed $p+q<1$ one may instead choose $C\log(1/p)<1$. A full block then occurs eventually almost surely. Perturb each range by a rotation of norm distance at most $1/N$ from the identity so that it meets every coordinate space of size $|S|$ trivially. This is possible by genericity for finitely many masks. The largest eigenvalue is now strictly below one and tends to one, with the same bulk and $\eta_N=O(1/\log N)$. Complementing both mask and projection covers $p+q>1$. Complementing the projection exchanges upper and lower obstructions.

\section{Random paving}
\begin{proof}[Proof of Theorem~\ref{paving}]
Put $C=(I+A_N)/2$. For a unitary $U$ the following is a rank-$N$ projection:
\[
 P=\begin{pmatrix}
 C & \sqrt{C(I-C)}U^*\\
 U\sqrt{C(I-C)} & U(I-C)U^*
 \end{pmatrix}.
\]
Indeed it is the range projection of the isometry with blocks $\sqrt C$ and $U\sqrt{I-C}$. Choose $U$ Haar. By concentration and a union bound, the cross entries and the deviations of the bottom block from $(1-\tr C/N)I$ are $O(\sqrt{\log N/N})$ almost surely. Fix such a sequence. The centered projection satisfies \eqref{rate}, decreasing $a_N$ if necessary.

For $p<p'<1/2$ compress $P$ to $\lfloor 2p'N\rfloor$ coordinates. Except with exponentially small probability at least $|S|$ lie in the first block by hypergeometric concentration. Choose $S$ uniformly among these, using a fresh uniform sample on failure. By symmetry its marginal is correct. Theorem~\ref{edges} and interlacing bound the limiting upper norm of $2C_S-I$ by $2\sqrt{p'(1-p')}$. One can extend any given coupling of the $S$ by the conditional sampling law. Let $p'\downarrow p$ along a sequence. For $p=1/2$ the contraction bound suffices.

For sharpness let $B=2P-I$ with $P$ a real Haar projection of rank $\lfloor N/2\rfloor$. Write $m=|S|$ and fix $t<2\sqrt{p(1-p)}$. For a fixed $S$,
\[
 m^{-1}\tr(B_S-tI)_+
\]
has expectation bounded away from zero by the Haar bulk law. As a function of the conjugating rotation it is $4/\sqrt m$-Lipschitz in Hilbert--Schmidt distance by Hoffman--Wielandt. Haar concentration bounds the probability of vanishing by $2\exp(-c_t Nm)$, absorbing all $2^N$ choices. Take a countable sequence of $t$ tending to the edge. Almost surely the entries are $O(\sqrt{\log N/N})$. Subtract the diagonal and divide by one plus its norm. This costs $o(1)$ in operator norm. Fixing a realization proves the lower bound.
\end{proof}

The lower bound also follows from the freeness of commutants in \cite[Theorem B]{JKE} and the free compression argument of \cite[Proposition 4.3]{PV}. In the eigenbasis of the first Haar unitary the diagonal ultraproduct lies in its commutant. A half-rank reflection in the eigenbasis of the second belongs to the other commutant. The direct argument above gives a simultaneous finite-dimensional estimate.

\section{Kronecker projections and matrix completion}\label{random}
Suppose the entries indexed by $S$ are missing from a low-rank matrix. Let $P,Q$ project onto the orthogonal complements of its column and row spaces. In column-major order the matrix governing local recovery is
\[
 H=(Q\otimes P)_{S,S}.
\]
The local linear factor of iterative hard thresholding is $1-\lambda_{\min}(H)$ when $H$ is positive definite \cite[Theorem 1]{VCR}. Vu, Chunikhina and Raich obtained the limiting empirical law under a concentration hypothesis and conjectured that its lower edge gives the limit of the least eigenvalue \cite[Theorem 3 and Conjecture 1]{VCR}.

We show that this prediction holds for independent Haar spaces. We then change the spaces in a vanishing fraction of directions. The limiting law and concentration persist, but the least eigenvalue can approach zero arbitrarily fast. Both spaces can have constant leverage scores, and the number of small eigenvalues can grow almost as fast as the size of the matrix $H$.

For a projection $B$ of order $N$ and $z\in\mathbb C\setminus[0,1]$ put
\[
 G_A(z)=(B\Pi_A B-zI)^{-1}B,\qquad
 \xi_A(j,z)=(G_A(z))_{jj},\qquad
 \bar\xi_A(z)=\frac{\sum_{j\notin A}\xi_A(j,z)}{N-|A|}.
\]
Our concentration condition is local uniform convergence on this domain,
\begin{equation}\label{loo}
 \max_{A\in\{S\}\cup\{S\setminus\{i\}:i\in S\}}
 \max_{j\notin A}|\xi_A(j,z)-\bar\xi_A(z)|\longrightarrow0 .
\end{equation}
If $B=WW^*$, $W^*W=I$ and $w_j^*$ is row $j$ of $W$, then
\[
 \xi_A(j,z)=w_j^*\left(\sum_{a\in A}w_aw_a^*-zI\right)^{-1}w_j .
\]
For deterministic $W$, on deleting a specified position of a uniform ordered sample, the deleted label is uniform outside the remaining set $A$. Thus $\bar\xi_A$ is the conditional expectation in \cite[Definition 9, (22)]{VCR}. That definition writes $z\in\mathbb C$, although at zero the inverse is undefined whenever $|A|<\operatorname{rank} B$. We interpret (22) for every fixed nonreal $z$, as usual for Stieltjes transforms. Almost sure convergence in \eqref{loo} implies this version of (22).

\begin{theorem}[Independent Haar factors]\label{haar}
Let $B=P_d\otimes\cdots\otimes P_1$ for a fixed $d\ge2$ and independent real Haar orthogonal projections of ranks $k_a$ in dimensions $m_a$. Suppose
\[
 N=\prod_a m_a\to\infty,\qquad \min_a m_a\ge N^\gamma\quad(\gamma>0),
 \qquad k_a/m_a\to\alpha_a\in(0,1).
\]
Put $q=\prod_a\alpha_a$, $r_B=\prod_a k_a$ and $|S|=\lfloor pN\rfloor$, $0<p<1$. Almost surely the empirical law of $B_S$ tends to $\mu_{p,q}$, the least and greatest nontrivial eigenvalues tend to $b_-$ and $b_+$, and \eqref{loo} holds. Eventually almost surely the multiplicities at zero and one are respectively
\[
 (|S|-r_B)_+\quad(p\ne q),\qquad
 (|S|+r_B-N)_+\quad(p+q\ne1).
\]
\end{theorem}

\begin{proof}
By Haar concentration and a union bound, almost surely
\[
 \max_{i,j}|(P_a)_{ij}-(k_a/m_a)\delta_{ij}|=O(\sqrt{\log m_a/m_a})
\]
for each factor, with summable failure probabilities. Telescoping the tensor product gives polynomial decay, so Theorem~\ref{edges} applies conditionally on the factors. One can first use independent sampling across dimensions and then transfer the almost sure conclusion to arbitrary couplings by the two Borel--Cantelli lemmas applied to failures at each fixed tolerance.

For \eqref{loo} take $J=A^c$, $u=1-z$. On $J$ the matrix $G_A(z)$ equals $-I-u(B_J-uI)^{-1}$ by the complementary Gram identity. Proposition~\ref{entries} applies to each complementary mask at a fixed nonreal point, with a union bound over the positions deleted from the ordered sample. For Haar inputs the estimates are uniform on the good entry event above. A countable dense set and resolvent derivative bounds give local uniformity off $[0,1]$.
\end{proof}

The columns selected in a tensor eigenbasis form a Cartesian product. This differs from independently sampling rows and columns as in \cite{J,JX}. For two equal dimensions, entries sharing one coordinate typically have size $N^{-1/4}$, outside the range of \cite[Theorem 4.1]{JX}. For earlier work on tensor truncations see \cite{FN}.

\begin{theorem}[Deterministic factors]\label{det}
Fix $\alpha,p\in(0,1)$ and put $q=\alpha^2$, $N=m^2$, $k=\lfloor\alpha m\rfloor$, $s=|S|=\lfloor pN\rfloor$. Suppose $p\ne q$ and $p+q\ne1$. Given sequences of nonnegative integers $h_m^-,h_m^+$ with $h_m^-+h_m^+=o(N)$ and any $\varepsilon_m\downarrow0$ with $\varepsilon_m>0$, there are deterministic rank-$k$ real projections $P_m,Q_m$ with diagonals identically $k/m$ such that almost surely:
\begin{enumerate}
\item the empirical law of $(Q_m\otimes P_m)_S$ tends to $\mu_{p,q}$ and \eqref{loo} holds for both $S$ and $S^c$,
\item eventually the multiplicities at zero and one are $(s-k^2)_+$ and $(s+k^2-N)_+$, and at least $h_m^-$ and $h_m^+$ nontrivial eigenvalues lie in $(0,\varepsilon_m]$ and $[1-\varepsilon_m,1)$, respectively.
\end{enumerate}
For $f_m=\max\{(h_m^-+h_m^+)/m^2,1/m\}$, off-diagonal entries of either factor are $O((\log(1/f_m))^{-1/2})$.

If $p<q$ and $h_m^+=0$, the law, concentration, absence of zeros and lower outlier conclusions hold even for $p+q=1$. The entry bound in this lower-only case is $O((\log(1/f_m))^{-1})$.
\end{theorem}

\begin{corollary}\label{completion}
Let $0<p<\alpha^2<1$ and $k=\lfloor\alpha m\rfloor$. The local linear factor in \cite[(9)]{VCR} tends almost surely to $1-b_-(p,\alpha^2)$ for independent Haar complementary spaces of dimension $k$ in $\mathbb R^m$. For every sequence $a_m\to\infty$ there are deterministic rank-$(m-k)$ targets satisfying \eqref{loo}, with coherence one and all nonzero singular values one, for which the factor tends almost surely to one. Almost surely, for all sufficiently large $m$ the observation differential is injective and its inverse on its image has norm greater than $a_m$. Thus Conjecture 1 of \cite{VCR} fails under the interpretation of (22) above.
\end{corollary}

The proof of Theorem~\ref{det} is in Appendix~\ref{plant}.

\begin{proof}[Proof of Corollary~\ref{completion}]
Let $\mathcal T$ be the tangent space at a rank-$(m-k)$ matrix $M$. Its orthogonal projection is $X\mapsto X-PXQ$. This is the derivative at $M$ of nearest rank-$(m-k)$ approximation by the singular value gap. On missing coordinates the iteration therefore has derivative $I-H$, $H=(Q\otimes P)_S$. For $H>0$ the spectral radius is $1-\lambda_{\min}(H)$. This is a local linearization and gives no uniform basin of attraction.

Let $L=\Pi_{S^c}|_{\mathcal T}$ be the observation differential and $C=E_S^*|_{\mathcal T}$. In Euclidean norms,
\[
 CC^*=I-H,\qquad L^*L=I_{\mathcal T}-C^*C,\qquad
 \sigma_{\min}(L)^2=\lambda_{\min}(H).
\]
The last equality follows by taking norms of $C$. Thus $H>0$ gives a local embedding with inverse differential norm $\lambda_{\min}(H)^{-1/2}$ on the image, in the terminology of \cite{BV}.

Apply Theorem~\ref{haar} with two equal dimensions for the first assertion. For the second, take Theorem~\ref{det} with $h_m^-=1$, $h_m^+=0$ and
\[
 \varepsilon_m=(1+m+\max_{i\le m}|a_i|)^{-2}.
\]
Choose orthonormal bases $U,V$ of the two kernels and put $M=UV^*$. Its nonzero singular values equal one and both coherences equal $m(1-k/m)/(m-k)=1$. By \eqref{loo} the concentration assumption holds on the stated domain. Yet eventually $0<\lambda_{\min}(H)\le\varepsilon_m$ almost surely. For example $\alpha=1/2$, $p=1/8$ and $4\mid m$ give exact fractions in \cite[Conjecture 1]{VCR} with missing density $p$ and observed density $1-p$.
\end{proof}

\appendix
\section{Deterministic factors with exceptional eigenvalues}\label{plant}

We prove Theorem~\ref{det}. A sparse direction nearly in the kernel of one factor gives a small Rayleigh quotient whenever the mask contains its support in a single column. Two sparse directions nearly in the respective ranges give a quotient near one on a rectangle. We use both the mask and its complement so the quotients are tested on the side without a forced eigenvalue at the endpoint in question.

\subsection{Fully sampled rectangles}
Abbreviate $h^\pm=h_m^\pm$ and put
\[
 u=\log(1/f_m),\quad H=h^-+h^++m,\quad p_m=s/m^2,\quad r=\min(p_m,1-p_m).
\]
Choose $c>0$ with $c|\log\min(p,1-p)|<1/2$. For large $m$ set
\[
 L_-=\lfloor cu\rfloor,\quad L_+=\lfloor\sqrt{cu}\rfloor,\qquad
 d_-=\left\lceil\frac{4H}{m r^{L_-}}\right\rceil,\quad
 d_+=\left\lceil\sqrt{\frac{4H}{r^{L_+^2}}}\right\rceil .
\]
Use kernel rectangles ($d_-$) if $h^->0$ and $p<q$, or if $h^+>0$ and $p+q>1$. Use range rectangles ($d_+$) if $h^->0$ and $p>q$, or if $h^+>0$ and $p+q<1$. Set the count of each unused family to zero. Since $H\le3m^2 f_m$ and $r^{-L_-},r^{-L_+^2}\le f_m^{-1/2+o(1)}$,
\begin{equation}\label{sparse}
 d_-L_-+d_+L_+=o(m),\qquad (d_-+d_+)/m=o(u^{-a})\quad(a>0).
\end{equation}

Permute the first factor's coordinates uniformly to obtain disjoint supports of lengths $L_-$ and $L_+$, in numbers $d_-$ and $d_+$ respectively. Let $V,U$ be the matrices of their normalized indicators. Independently choose $d_+$ disjoint supports of length $L_+$ in the second factor with normalized indicators $U'$. These choices are independent of all masks and Haar factors.

Kernel rectangles are supports of $V$ paired with individual coordinates of the second factor. Range rectangles are products of supports of $U$ and $U'$. In Bernoulli sampling of mean $p_m$ the expected numbers of fully selected rectangles are $d_-m p_m^{L_-}$ and $d_+^2 p_m^{L_+^2}$. Replace $p_m$ by $1-p_m$ for fully unselected rectangles. Each active count is a sum of independent indicators with total expectation at least $4H$. Chernoff's bound and conditioning on the binomial mode give failure probability $O((m^2+1)e^{-c'H})$ for obtaining at least $h^-+h^+$ rectangles of each required kind. This is summable.

\begin{lemma}\label{tests}
Let $V$ consist of normalized indicators of $d$ disjoint uniformly permuted supports of common size $L\to\infty$ with $L=O(\log m)$ and $dL=o(m)$. Let $\mathcal X$ be a family of at most $Cm^4$ matrices with $m$ rows and Frobenius norms at most $C$. Suppose that $\mathcal X$ is independent of the random supports defining $V$. Then almost surely $\max_{X\in\mathcal X}\|V^*X\|_F=o(1)$.
\end{lemma}

\begin{proof}
Condition on the family. For each matrix at most $C^2m^{1/5}$ rows have norm above $m^{-1/10}$. The probability that a given support contains twelve or more such rows is at most $(C'Lm^{-4/5})^{12}$ by a union bound over positions. Sum over the matrices and $d\le m$ supports. Eventually the squared contribution from these large rows is at most $12C^2/L$ by Cauchy--Schwarz and disjointness.

For the other rows let $u_i$ be their squared norms, setting the large entries to zero. Then $\sum u_i\le C^2$ and $\sum u_i^2\le C^2m^{-1/5}$. On the union of the supports the selected sum has mean $o(1)$. For independent Bernoulli selectors of mean $dL/m$, Hoeffding's inequality bounds the probability of exceeding the mean by $m^{-1/20}$ by $\exp(-c'm^{1/10})$. Conditioning on size costs at most $m+1$, still summable after the union bound. The selected sum bounds the squared contribution of the small rows.
\end{proof}

\subsection{Changing the ranges}
Start with independent Haar projections $P,Q$ of rank $k$. Put $F=[V,U]$, $F'=U'$. Almost surely
\[
 \|F^*PF-(k/m)I\|+\|(F')^*QF'-(k/m)I\|\to0 .
\]
Indeed, conditional on the directions, apply Haar concentration to quadratic forms on a $1/4$-net of size at most $9^{\operatorname{rank}F}$ and similarly for $F'$. The dimensions are $o(m)$, so failures at fixed tolerance are summable.

For $0<t\le1$ let $P(t)$ project onto $D_t\im P$, where
\[
 D_t=tVV^*+t^{-1}UU^*+I-FF^*,\qquad
 P(t)=D_tZ(Z^*D_t^2 Z)^{-1}Z^*D_t
\]
and $Z$ is an orthonormal basis matrix of $\im P$. Define $Q(t)$ similarly using $U'$ alone. Since $D_t^2\ge I-FF^*$ and $\|F^*PF\|$ stays below one by a fixed margin, $Z^*D_t^2 Z\ge c_\alpha I$. Compressing the formula to $V$ gives $\|P(t)V\|\le C_\alpha t$. Apply the same argument to the complementary range $D_t^{-1}\ker P$ and to $Q$ to obtain
\begin{equation}\label{near}
 \|P(t)V\|+\|(I-P(t))U\|+\|(I-Q(t))U'\|\le C_\alpha t .
\end{equation}
Moreover,
\begin{equation}\label{localized}
 \im(P(t)-P)\subset E_P=\im[F,PF],\qquad
 \im(Q(t)-Q)\subset E_Q=\im[F',QF'] .
\end{equation}
Indeed $E_P$ reduces $P$ and $D_t$ is the identity on its orthogonal complement. Thus the changes in the two factors have rank $o(m)$ and that in the tensor product has rank $o(m^2)$.

Identify vectors with matrices by column stacking. On the span of kernel rectangles $v_a e_j^*$, \eqref{near} gives $\|P(t)X\|_F\le C_\alpha t\|X\|_F$. On the span of range rectangles $u_a(u_b')^*$ it gives
$\|X-P(t)XQ(t)\|_F\le C_\alpha t\|X\|_F$
by separating the left and right errors. On rectangles contained in the mask these squared relative errors bound the Rayleigh quotients of the compression and its complement to the identity, respectively.

At $t=1$ the required maximal ranks on $S,S^c$ hold eventually by Theorem~\ref{haar} applied at densities $p$ and $1-p$, with $|S^c|=\lceil(1-p)m^2\rceil$ as allowed by Theorem~\ref{edges}. For each fixed mask a nonzero minor at one remains nonzero outside a null set by real analyticity on $t>0$. There are finitely many masks per dimension. Draw $T$ independently with a density on $(0,\min(1,c_0\sqrt{\varepsilon_m}))$ for a sufficiently small fixed $c_0>0$. Almost surely every required rank attained at one persists at $T$.

\subsection{Preserving concentration}
Set $B=Q\otimes P$, $\widetilde B=Q(T)\otimes P(T)$ and $\Delta=\widetilde B-B$. For $x=\operatorname{vec} X$, \eqref{localized} gives
\[
 \|\Delta x\|\le 2\|\Pi_{E_P}X\|_F+2\|X\Pi_{E_Q}\|_F ,
\]
where $\Pi$ here denotes subspace projection. With $C=F^*PF$, an orthonormal basis matrix of $E_P$ is
\[
 [F,(I-FF^*)PF(C-C^2)^{-1/2}].
\]
Hence $\|\Pi_{E_P} X\|_F\le C_\alpha(\|F^*X\|_F+\|F^*PX\|_F)$, and similarly for $E_Q$.

Fix $z$ outside $[0,1]$. For $A=S,S^c$ and all their one-index deletions take the matricizations of $e_j,G_A e_j,\Pi_A G_A e_j$ for every $j$. Include their left products by $P$, and the transposes of the original matrices and their left products by $Q$. This family of $O(m^4)$ bounded Frobenius norm tests is independent of the sparse directions. Lemma~\ref{tests} applied separately to each family of indicators gives, uniformly in $A,j,T$,
\[
 \|\Delta e_j\|+\|\Delta G_A e_j\|+\|\Delta\Pi_A G_A e_j\|=o(1).
\]
Writing $\widetilde R_A=(\widetilde B\Pi_A\widetilde B-zI)^{-1}$, we have
\[
 \widetilde G_A-G_A=\widetilde R_A\Delta-
 \widetilde R_A(\widetilde B\Pi_A\Delta+\Delta\Pi_A B)G_A.
\]
Since $BG_A=G_A$, each column tends uniformly to zero in norm. Use a countable dense set and resolvent derivative bounds for local uniformity. This preserves \eqref{loo}. The rank bound following \eqref{localized} preserves the empirical limit by interlacing.

\subsection{Balancing the diagonals}
A small additive perturbation could exceed $\varepsilon_m$. We use diagonal changes of coordinates because they preserve every coordinate support.

\begin{lemma}\label{balance}
Let $R$ be a real projection of rank $r$ in dimension $m$, with $\eta=\max_i|R_{ii}-r/m|=o(1)$. If for some fixed $c>0$ eventually
\begin{equation}\label{mix}
 \min_{i\ne j}\sum_{a\notin\{i,j\}}\min(R_{ia}^2,R_{ja}^2)\ge c ,
\end{equation}
then a positive diagonal $D$ with $\|D-I\|=O(\eta)$ makes the projection onto $D\im R$ have diagonal identically $r/m$.
\end{lemma}

\begin{proof}
Take $R=ZZ^*$ with orthonormal columns and let $R(x)$ project onto $D(x)\im R$, $D(x)=\diag(e^{x_i/2})$. The gradient of
\[
 \log\det(Z^*D(x)^2Z)-(r/m)\sum_i x_i
\]
is $g(x)=\diag R(x)-(r/m)\mathbf1$. Differentiation gives Hessian $H(x)=\diag(R(x)_{ii})-R(x)\circ R(x)$, a graph Laplacian with edge weights $R(x)_{ij}^2$. For a mean-zero vector $y$ with maximum at $i$ and minimum at $j$, the two differences at each common neighbor sum to $y_i-y_j$. Thus
$(H(0)y)_i-(H(0)y)_j\ge c(y_i-y_j)$.
On the mean-zero subspace $H_0=H(0)$ has inverse of sup norm at most $2/c$.

The projection formula used for $P(t)$ makes $R(x)$ Lipschitz from the sup norm to the operator norm on a small ball, uniformly in $m$. For projections $R_1,R_2$,
\[
 \max_i\sum_j |(R_1)_{ij}^2-(R_2)_{ij}^2|\le2\|R_1-R_2\|
\]
by Cauchy--Schwarz on each row. Hence $H(x)$ is Lipschitz in the induced sup norm. On the mean-zero ball of radius $2\|H_0^{-1}\|_{\infty\to\infty}\eta$, the map $x\mapsto x-H_0^{-1}g(x)$ eventually has Lipschitz constant at most $1/2$ and maps the ball into itself. Its fixed point gives the claim.
\end{proof}

We check \eqref{mix} first for $P$. Haar concentration gives almost surely
\[
 \max_i|P_{ii}-k/m|+\max_{i\ne j}|P_{ij}|=O(\sqrt{\log m/m}).
\]
For a pair of columns let $A$ be their principal two-by-two block and $F_0$ the remaining rows of these columns. Then $F_0^*F_0=A-A^2$. Conditional on $A$ with $A-A^2>0$, rotational invariance gives
\[
 F_0\ \overset{\mathrm{law}}{=}\ G(G^*G)^{-1/2}(A-A^2)^{1/2}
\]
for a standard real $(m-2)$-by-two Gaussian matrix $G$. With exponentially small failure probability $G^*G/(m-2)$ is close to the identity and a positive fraction of rows lie in $[1,2]^2$. Since $A-A^2$ is uniformly close to $\alpha(1-\alpha)I$, both coordinates in these rows of $F_0$ have magnitude at least $c'/\sqrt m$. A union bound over pairs proves \eqref{mix}, also for $Q$ and both complements.

Conditional on the directions, concentration on the same net as before and a union bound over rows give
\[
 \max_i\|e_i^*(P-(k/m)I)F\|=
 O\left(\sqrt{(\operatorname{rank} F+\log m)/m}\right),
\]
since the fixed-vector tail at tolerance $\tau$ is $O(e^{-c_\alpha m\tau^2})$. The same holds for $Q,F'$. Let $L_*$ be the shortest active support length. Disjointness gives $\max_i\|e_i^* F\|\le L_*^{-1/2}$. From \eqref{sparse} and the basis of $E_P$ we obtain $\max_i\|\Pi_{E_P}e_i\|=O(L_*^{-1/2})$ and similarly for $E_Q$. By \eqref{localized} each difference is supported on the indicated subspace on both sides. Its rows have norm $O(L_*^{-1/2})$ and its entries are $O(L_*^{-1})$. The row estimate in Lemma~\ref{balance} therefore preserves \eqref{mix}.

Apply Lemma~\ref{balance} to $I-P(T),I-Q(T)$ and define projections $P_*,Q_*$ by
\[
 \ker P_*=D_L\ker P(T),\qquad \ker Q_*=D_R\ker Q(T).
\]
Their diagonals equal $k/m$. Both diagonal scalings differ from the identity by $O(L_*^{-1})$, and the same holds for the changes in the projections in operator norm. This preserves the empirical law and \eqref{loo} by the resolvent identity and gives the asserted entry estimates. With no active family one simply balances the Haar factors with error $O(\sqrt{\log m/m})$.

The final tensor range is the image of the previous one under $X\mapsto D_L^{-1}XD_R^{-1}$. Thus unit eigenspaces on any mask retain their dimensions. For kernels use
\[
 P_*YQ_*=0\quad\Longleftrightarrow\quad
 P(T)D_L^{-1}YD_R^{-1}Q(T)=0 .
\]
All these diagonal maps preserve supports. For kernel rectangles take $Y=D_L X$. Then $\|P_*YQ_*\|_F\le\|D_L\|\|P(T)X\|_F\le C_\alpha T\|Y\|_F$. For range rectangles use $Y=D_L^{-1}XD_R^{-1}$, whose distance to the final range is at most $\|D_L^{-1}\|\|D_R^{-1}\|$ times the original distance. By minimax the endpoint errors are $O_\alpha(T^2)$, hence at most $\varepsilon_m$ by the choice of $c_0$.

\subsection{Which rectangles to use}
For lower outliers use kernel rectangles in $S$ if $p<q$. If $p>q$ use range rectangles in $S^c$, where there are no unit eigenvalues since $1-p+q<1$. For upper outliers use range rectangles in $S$ if $p+q<1$ and kernel rectangles in $S^c$ if $p+q>1$. In each case the chosen endpoint has no forced eigenvalues on the test mask. Complementary nontrivial eigenvalues pair as in Section~\ref{transport}. For lower outliers alone with $p<q$, only $L_-$ is needed and the upper critical line causes no difficulty.

Finally choose independent masks across dimensions. The balancing iteration is measurable. In exceptional dimensions where the construction cannot be performed use any constant-diagonal rank-$k$ projection, available by Schur--Horn. Almost surely this substitution occurs only finitely often. Fubini fixes a deterministic sequence of all geometric choices, including the parameters $T$, for which the conclusions hold almost surely. With these choices fixed, failures at each fixed tolerance depend only on the mask at that dimension. Independence and the second Borel--Cantelli lemma give summability. The first lemma now gives the same conclusions under any coupling, using countably many tolerances, a compact exhaustion for \eqref{loo} and a metric for weak convergence. This proves Theorem~\ref{det}.

\end{document}